\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,hmargin=30mm,top=29mm,bottom=30mm,headheight=14pt,headsep=14pt]{geometry}
\usepackage{enumitem,xcolor}
\definecolor{link}{RGB}{21,67,108}
\usepackage[colorlinks=true,allcolors=link,bookmarksnumbered=true,
 pdfauthor={Saijun Wang},
 pdftitle={Local boundedness of volume multiplicities for hyperbolic 3-manifolds}]{hyperref}
\setlist{topsep=4pt,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\td}{\operatorname{trdeg}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ii}{\mathrm i}
\newcommand{\cV}{\mathcal V}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\step}[1]{\par\medskip\noindent\textit{#1.}\enspace}
\allowdisplaybreaks[2]
\begin{document}
\title[Volume multiplicities of hyperbolic 3-manifolds]{Local boundedness of volume multiplicities\\ for hyperbolic $3$-manifolds}
\author{Saijun Wang}
\address{School of Mathematical Sciences, East China Normal University, Shanghai 200241, China}
\email{52285500010@stu.ecnu.edu.cn}
\date{January 1, 2027}
\begin{abstract}
We propose a proof that for each $V>0$ the number of complete hyperbolic
$3$-manifolds of volume $v$ up to isometry is uniformly bounded for
$0<v\le V$, as asked by Gromov. The argument reduces the problem to
counting simultaneous Dehn fillings of a fixed cusped manifold.
It excludes nonconstant real analytic semialgebraic arcs in the volume
levels for long fillings and uses interpolation determinants to count
integral coefficients. A short-interval estimate allows the coefficients
to grow at unrelated rates. We also treat orientable hyperbolic
$3$-orbifolds.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{The multiplicity problem}
Throughout, hyperbolic manifolds and orbifolds are connected, complete,
of finite volume and of curvature $-1$, unless we explicitly discuss
an incomplete deformation. We count unmarked isometry classes and
allow isometries of either orientation. Put
\[
 N(v)=\#\{X:\ X\text{ is an orientable hyperbolic $3$-manifold and }
                         \Vol X=v\}.
\]
Both closed and cusped manifolds occur in this count.
The J{\o}rgensen--Thurston theory implies $N(v)<\infty$ for every $v$.
Gromov asked whether $N$ is locally bounded \cite[p.~42]{Gr}.
Pointwise finiteness leaves open the possibility that distinct volumes
$v_i$ approach a finite limit while $N(v_i)$ tends to infinity.
We propose the following answer.

\begin{theorem}\label{main}
For each $V>0$ there is a constant $C(V)<\infty$ such that
\[
                 N(v)\le C(V)\qquad(0<v\le V).
\]
The same assertion holds, with possibly different bounds, for all
hyperbolic $3$-manifolds together and for orientable hyperbolic $3$-orbifolds.
\end{theorem}

The dependence on $V$ is necessary. Millichap \cite{Mil} constructed
families of unbounded multiplicity as the volume increases.
Our bounds are qualitative.

\subsection{Why simultaneous Dehn fillings arise}
Suppose a sequence as above existed, with $v_i\to t$.
Choose one manifold of each volume $v_i$. After passage to a subsequence,
all the chosen manifolds are obtained by Dehn filling a single cusped
manifold $M$. In this operation one attaches solid tori at some or all
of the cusps. The meridian of each attached solid torus determines
a slope on the corresponding boundary torus. The slopes in the
subsequence become long at every filled cusp, and the volumes converge
to $\Vol M$. In particular $\Vol M=t$.

This argument describes one chosen manifold at each volume. To control
$N(v_i)$ we must account for \emph{every} manifold at that volume.
There are only finitely many possible parents of volume $t$.
If their long fillings missed manifolds arbitrarily close to $t$, we
could repeat the subsequence argument using only the missed manifolds.
The limit would be one of the same parents, a contradiction.
Proposition~\ref{cover} makes this precise with a separate length
threshold for each parent. It remains to bound the contribution of
one parent, uniformly as the target volume varies.

Fix ordered bases on the cusp tori of $M$. A slope is represented by a primitive pair $(p,q)\in\Z^2$ up to sign. Its \emph{height} is
$(p^2+q^2)^{1/2}$. We use the symbol $\infty$ for an unfilled cusp
and write $M(\mathbf a)$ for the result of the simultaneous filling.
Here and below the word \emph{finite} applied to a coefficient
means that it differs from $\infty$.

\begin{theorem}[Long fillings of a fixed parent]\label{local}
Let $M$ be an orientable hyperbolic $3$-manifold with any number of cusps.
There are $L_M,C_M<\infty$ such that, for every $v\in\R$, at most
$C_M$ tuples $\mathbf a$ have all finite heights at least $L_M$ and
give a hyperbolic filling $M(\mathbf a)$ of volume $v$.
\end{theorem}

Different tuples can give the same isometry class. We prove the stronger
count in coefficient space, allowing both signs and, in the analytic
argument, nonprimitive integral pairs as well. The extra pairs describe
orbifold fillings, as explained in Section~\ref{extensions}.
The bound applies to partial fillings, including the empty filling.
For a closed parent there is only the empty tuple.

\begin{corollary}\label{single}
For an orientable one-cusped hyperbolic $3$-manifold the number of
hyperbolic filling slopes of any given volume is uniformly bounded,
independently of the target volume.
\end{corollary}
\begin{proof}
Add to $C_M$ the number of slopes below height $L_M$, which is finite.
With several cusps, bounding one height leaves the other heights free,
so this last argument is specific to one cusp.
\end{proof}

\subsection{Earlier work}
Hodgson and Masai \cite[\S9, Question~(2)]{HM} state the reduction
to a fixed cusped manifold. Jeon \cite[Theorem~1.4]{Jeon} proved
the one-cusp bound for quadratic cusp shape. For a nonquadratic cusp
shape, Jeon and Oh \cite[Theorem~1.13]{JO} bounded the multiplicity
at the volume of a long $(p,q)$-filling by
$O_{M,\eps}((|p|+|q|)^\eps)$ for every $\eps>0$.
Corollary~\ref{single} has no restriction on cusp shape.
Jeon's two-cusp classification results \cite{JOne,JTwo} use
core holonomies and pseudo complex volume. We assume only equality
of ordinary hyperbolic volumes. In particular the argument does not
require the real-to-complex volume implication in
\cite[Conjecture~1.7]{JO}.

Jeon and Oh already use Ax's theorem, level curves and interpolation
\cite[\S\S5--6]{JO}. Their Claim~6.3 concerns levels selected under
a growth hypothesis in a contradiction argument. Our
Proposition~\ref{noarc} treats every level in the long region,
even when several cusps vary and the other coefficients are fixed
real parameters. This distinction matters because a transcendental
function can have algebraic level sets, as $\exp(x^2+y^2)$ illustrates.
Our interpolation argument uses the uniform analytic decomposition
of Binyamini and Novikov \cite{BN}.

\subsection{Outline of the proof}
We work near the complete structure of the parent. Large filling
coefficients give small logarithms of peripheral holonomies.
Section~\ref{geo} describes this change of variables and states
the volume formula used below. Section~\ref{arcs} proves
that a real analytic semialgebraic arc of coefficients with constant
volume must be constant. The key is an equality of transcendence
degrees that allows two independent variations in a linear system.

The remaining argument separates two difficulties.
First suppose the heights lie in $[H,H^A]$ for a fixed $A$.
All the corresponding logarithms then lie in a single ball of radius
$O(H^{-1})$. On an $r$-dimensional smooth algebraic set of coefficients,
the volume equation reduces the local complex dimension to at most
$r-1$ by the arc result. Consequently $O(d^{r-1})$ functions suffice
to approximate the evaluations of order $d^r$ monomials on this
shrinking ball. Integrality turns the approximation into a polynomial
relation of bounded degree. Repeating the dimension drop bounds
the number of points (Section~\ref{balanced}).

Second, the heights can be as different as those of $(k,1)$ and
$(k^k,1)$. Leaving the second cusp complete changes the volume by
very little, but exact equality of the resulting volumes can be lost.
Section~\ref{cond} measures this change uniformly in the other
coefficients. Section~\ref{scales} proves a counting estimate for
a short interval of volumes and then inducts on the number of
cusps still to be filled. Section~\ref{extensions} treats orbifolds
and nonorientable manifolds. Appendix~\ref{variation} verifies the
volume normalization. Appendix~\ref{one} gives an elementary degree
estimate for the interpolation step with one varying cusp.

\section{Preliminaries}\label{geo}
\subsection{Slopes, markings and volume convergence}
A cusp of an orientable hyperbolic $3$-manifold has a neighborhood
$T^2\times[0,\infty)$ with metric $ds^2+e^{-2s}g_0$ for a flat metric
$g_0$ on $T^2$. Truncating the cusp leaves a boundary torus.
A basis $(m_j,\ell_j)$ of its first homology identifies a primitive
class $p_jm_j+q_j\ell_j$ with a simple closed curve, unique up to
isotopy with the prescribed orientation. Gluing in a solid torus
so this curve bounds a meridian disk determines the filling up to
homeomorphism, since a change of gluing preserving the meridian
extends across the solid torus. By rigidity, a hyperbolic result then
has a well-defined volume. This is the volume of the complete metric
on the filled manifold. The operation does not keep the metric of
the truncated parent fixed.

\begin{example}\label{two}
If $M$ has two cusps, $M(\infty,\infty)=M$, a hyperbolic
$M(a_1,\infty)$ has one cusp and a hyperbolic $M(a_1,a_2)$ is closed
for finite $a_1,a_2$. A nonempty filling of a one-cusped parent
produces a closed manifold. Thus even the topology of the outputs
requires us to allow several cusps and partial fillings.
\end{example}

We write $\mathbf a^{(i)}\to\infty$ if, for every $L>0$, eventually
\emph{each} row is either $\infty$ or has height at least $L$.
For example $((i,1),(1,0))$ fails this condition.
A fixed change of basis multiplies heights by factors bounded above
and away from zero. Precisely, for $P\in\mathrm{GL}_2(\Z)$ we have
$\norm{P^{-1}}^{-1}\norm a\le\norm{Pa}\le\norm P\norm a$,
using operator norms. Throughout, $\norm{\cdot}$ on vectors is the
Euclidean norm. We write $f\asymp g$ for two nonnegative quantities
when $c g\le f\le C g$ for fixed $0<c\le C$.

\begin{theorem}[J{\o}rgensen--Thurston compactness and hyperbolic Dehn filling]\label{JT}
For orientable hyperbolic $3$-manifolds the following assertions hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item From any sequence of pairwise nonisometric manifolds of bounded
volume one can extract a subsequence homeomorphic to fillings
$M(\mathbf a^{(i)})$ of one hyperbolic parent, with
$\mathbf a^{(i)}\to\infty$.
\item For a fixed parent, such fillings are eventually hyperbolic and
$\Vol M(\mathbf a^{(i)})\to\Vol M$. A nonempty hyperbolic filling
has strictly smaller volume than the parent.
\item For each real $t$ the set $\mathcal P_t$ of isometry classes of
volume $t$ is finite.
\end{enumerate}
\end{theorem}
For these statements see \cite[\S15.1.1, Theorem~15.4.1,
Proposition~15.4.13 and Corollary~15.4.14]{Ma}.
Indeed (c) follows from (a) and (b). An infinite sequence of distinct
manifolds of volume $t$ would have a parent of volume $t$, and all
but at most one of the fillings in the subsequence would decrease volume.

For each isometry class choose once and for all a representative
with a fixed basis at each cusp. Use these representatives in
$\mathcal P_t$.

\begin{proposition}[Coverage near a volume]\label{cover}
Assign an arbitrary positive threshold $L(M)$ to each marked representative
$M$. Write $\mathcal F_M$ for the isometry classes of its hyperbolic
fillings with every finite height at least $L(M)$, including $M$ itself.
For each $t\in\R$ there is a $\delta_t>0$ such that
\begin{equation}\label{covering}
 \{X:|\Vol X-t|<\delta_t\}\ \subseteq\
                         \bigcup_{M\in\mathcal P_t}\mathcal F_M .
\end{equation}
\end{proposition}
\begin{proof}
Otherwise choose $X_i$ outside the union with $|\Vol X_i-t|<1/i$.
Equality $\Vol X_i=t$ is impossible because the empty filling is allowed.
Each fixed isometry class can therefore occur only finitely often.
Pass to a pairwise distinct subsequence. Its volumes are bounded by
$|t|+1$, so Theorem~\ref{JT}(a) applies. By (b) the resulting parent
has volume $t$. Transport the slopes to its representative in
$\mathcal P_t$ by one fixed isometry. This permutes the cusps and
makes a fixed integral change of basis at each. Every finite height
eventually exceeds the prescribed threshold of that representative.
This contradicts the choice of the sequence.
\end{proof}

\begin{corollary}\label{global}
Theorem~\ref{local} implies the orientable manifold case of
Theorem~\ref{main}.
\end{corollary}
\begin{proof}
Take $L(M)=L_M$ in \eqref{covering}. For each parent let $n_M(v)$
count its coefficient tuples in Theorem~\ref{local} at volume $v$.
For $|v-t|<\delta_t$, coverage gives
\begin{equation}\label{sum}
                 N(v)\le\sum_{M\in\mathcal P_t} n_M(v)
                 \le\sum_{M\in\mathcal P_t} C_M .
\end{equation}
Multiple descriptions of the same manifold only increase the sum.
The rightmost sum is independent of $v$ in this interval. If
$\mathcal P_t$ is empty, the interval contains no volume.
A finite subcover of $[0,V]$ by these open intervals and the largest of
the corresponding bounds give $C(V)$.
\end{proof}

\subsection{From topology to local coordinates}
We now fix a parent $M$. For the manifold proof all cusp sections
are tori. To avoid repeating the local argument we also allow the
flexible cusps of an orientable orbifold. Their sections are tori
and pillows, the latter being quotients of translation tori by
a half-turn. Rigid cusps stay complete. Section~\ref{extensions}
gives the precise filling convention.

Label the flexible cusps by $1,\dots,n$. The case $n=0$ in
Theorem~\ref{local} is immediate. Put
\[
 E=(\R^2)^n,\qquad
 w_j=\begin{cases}1&\text{torus},\\1/2&\text{pillow},\end{cases}
 \qquad
 \omega(X,Y)=\sum_{j=1}^n w_j\det(X_j,Y_j).
\]
Vectors in a two-dimensional factor are written in meridian--longitude
order. Thus $X_j$ denotes a pair while $X$ denotes the
vector of all pairs, and $\det((a,b),(c,d))=ad-bc$.
A torus of translations can be written $\C/(\Z+\tau\Z)$
after choosing a similarity sending the first period to $1$.
The second period $\tau$ is the cusp shape for this choice of basis.
Choose the order and signs of the generators so that $\Im\tau>0$.
The factor $1/2$ for a pillow divides the integral on the translation
torus by its covering degree.

\subsection{Local coordinates and the algebraic graph}
We use the local hyperbolic Dehn filling theorem in its peripheral form
\cite[\S4]{NZ}, \cite[Theorem 8.6, Proposition 8.7, Corollary 8.9 and
Propositions 8.10--8.11]{BMP}. We spell out the inputs.
Holonomy assigns to a loop the isometry relating the starting
and ending charts of its developed path. On each translation
subgroup the two generators commute. Their actions on the sphere
at infinity can be triangularized simultaneously. In affine
coordinates they are $w\mapsto \mathsf M w+b$ and $w\mapsto \mathsf L w+c$.
We call $\mathsf M,\mathsf L$ their multipliers. Both are one at the complete cusp.
For a pair with two distinct common fixed points, selecting the
other fixed point to send to infinity inverts both multipliers.
Use the branch of the logarithm near one with $\log 1=0$.
Along a tube the real part of each logarithm measures axial displacement
and its imaginary part measures angular displacement with a continuous
choice of angle.

In a small polydisc about $0\in\C^n$ the logarithms of the peripheral
multipliers are
\begin{equation}\label{graph}
 z=(u_j,v_j(u))_{j=1}^n=X+\ii Y,\qquad
 v_j(u)=u_j\tau_j(u),\qquad \Im\tau_j(0)>0.
\end{equation}
Here $X,Y\in E$ and $v_j,\tau_j$ are holomorphic. Our $\tau_j$ is the ratio $v_j/u_j$ extended across
$u_j=0$ by the hyperbolic sine identity in \cite[Corollary 8.9]{BMP}.
We denote the off-diagonal entry in that reference by $\sigma$
in Appendix~\ref{variation}. The logs are complex lengths,
so the eigenvalues of a local lift are $\exp(\pm u_j/2)$ up to common
sign. Generalized filling at a finite pair $a_j=(p_j,q_j)\in\R^2$
is given by
\begin{equation}\label{fill}
              a_j\cdot z_j=p_ju_j+q_jv_j=2\pi\ii .
\end{equation}
At $\infty$ one imposes $u_j=0$. For sufficiently large integral pairs,
the metric completion gives the indicated hyperbolic filling.
The right side in \eqref{fill} records zero axial displacement and
one full turn. An arbitrary long real pair is used only to
parametrize the deformation. Its completion need not be a hyperbolic
orbifold. Splitting into real and imaginary parts gives
\[
 \begin{pmatrix}\Re u_j&\Re v_j\\ \Im u_j&\Im v_j\end{pmatrix}
 \binom{p_j}{q_j}=\binom{0}{2\pi}.
\]
The determinant is $\Re u_j\Im v_j-\Re v_j\Im u_j$.
The inverse of this two-by-two matrix gives
\begin{equation}\label{den}
 D_j=\det(X_j,Y_j)=\Im(\overline{u_j}v_j)
       =|u_j|^2\Im\tau_j(u),\qquad
 a_j=\frac{2\pi}{D_j}(-\Re v_j,\Re u_j)
\end{equation}
whenever $u_j\ne0$. To see the uniform size estimate, write
$b_j=a_j/\norm{a_j}$. The real linear map
$(p,q)\mapsto p+q\tau_j(u)$ from $\R^2$ to $\C$ has determinant
$\Im\tau_j(u)>0$. It has no zero on the unit circle.
Continuity on the product of the unit circle with a small closed
polydisc gives constants $c_*,C_*>0$ independent of $j,b_j,u$ with
\[
 c_*\le |b_{j1}+b_{j2}\tau_j(u)|\le C_* .
\]
Since $u_j(p_j+q_j\tau_j(u))=2\pi\ii$, we have
\[
 \frac{2\pi}{C_*\norm{a_j}}\le |u_j|
      \le \frac{2\pi}{c_*\norm{a_j}},\qquad
 D_j\asymp\norm{a_j}^{-2}.
\]
These bounds use only a small solution. Its existence and uniqueness
for long real data will follow from Lemma~\ref{small}.

We next explain what is algebraic in these coordinates. A
semialgebraic set is specified by finitely many real polynomial
sign conditions joined by Boolean operations. Complex coordinates
are treated as pairs of real coordinates. We use the consequence
of the Tarski--Seidenberg projection theorem that composing
semialgebraic maps gives a semialgebraic map \cite[Ch.~2]{BCR}.
Indeed the graph of a composite is the projection of the two
graph conditions with their common intermediate variable.
This is needed for the \emph{exponentials} of the logarithmic
coordinates. We do not assume algebraicity of the logarithms.

\begin{lemma}\label{nash}
Over a sufficiently small ball about $\mathbf 1$ in the $e^u$ coordinates,
the graph of the exponentiated coordinates
$(e^{u_j},e^{v_j})_j$ is semialgebraic in real and imaginary parts.
\end{lemma}
\begin{proof}
Write $J_\gamma=\tr^2\rho(\gamma)$ on the
$\mathrm{PSL}_2(\C)$ character variety. A character records
conjugacy-invariant trace data of a representation $\rho$. We use
the algebraic character space, in which all these squared traces
are regular functions. Each individual element of $\mathrm{PSL}_2(\C)$
has two lifts to $\mathrm{SL}_2(\C)$ differing by sign, so the square
is well defined. No lift of the whole representation is needed.
For eigenvalues $s,s^{-1}$, squaring the trace gives
$s^2+2+s^{-2}$, and $\mathsf M=s^2$ for the chosen triangularization.
The $J_{m_j}$ of the chosen
translation generators are local analytic coordinates at the complete
character by \cite[Theorem 8.6]{BMP}. The inverse on a sufficiently
small ball is semialgebraic. Indeed its graph is cut out by the
algebraic equations of the variety and the coordinate map inside small
balls where the inverse is unique. Take $\mathsf M_j=e^{u_j}$, $\mathsf L_j=e^{v_j}$.
Since $J_{m_j}=2+\mathsf M_j+\mathsf M_j^{-1}$, all the functions $J_\gamma$ on this
branch are semialgebraic in $\mathsf M$ near $\mathbf 1$. Simultaneous
triangularization gives, for $\mathsf M_j\ne 1$ close to $1$,
\[
 \mathsf L_j=\frac{J_{m_j\ell_j}-2-\mathsf M_j^{-1}(J_{\ell_j}-2)}
                    {\mathsf M_j-\mathsf M_j^{-1}} .
\]
Here $J_{m_j\ell_j}-2=\mathsf M_j \mathsf L_j+(\mathsf M_j \mathsf L_j)^{-1}$, so subtracting
$\mathsf M_j^{-1}(J_{\ell_j}-2)$ cancels the reciprocal term. At $\mathsf M_j=1$
the value is $\mathsf L_j=1$ by \eqref{graph}. This last case is itself
semialgebraic. This argument
uses one local branch even when a larger peripheral image is singular.
\end{proof}

\subsection{The differential and the sign}
There is a real analytic volume function $\cV(u)$ on a small polydisc.
Real analyticity here refers to the $2n$ real coordinates
$(\Re u,\Im u)$. The function takes the hyperbolic filling volumes
at the integral data above, and
\begin{equation}\label{vol}
 \cV(0)=\Vol M,\qquad 2\,d\cV=-\omega(X,dY).
\end{equation}
See \cite[\S5, eq.~(45)]{NZ} for the manifold convention and
Appendix~\ref{variation} for a derivation including pillow cusps.
In particular,
\begin{equation}\label{vol2}
 \cV(0)-\cV(u)=\tfrac14\sum_j w_j\Im\tau_j(0)|u_j|^2
                          +O(\norm{u}^3).
\end{equation}

\noindent
To verify \eqref{vol2}, on the radial path
$t\mapsto tu$ write $z(tu)=t z^{(1)}+O(t^2\norm u^2)$ where
$z^{(1)}_j=(u_j,\tau_j(0)u_j)$ and $0\le t\le1$.
Differentiating the convergent Taylor series gives
$\frac{d}{dt}Y(tu)=\Im z^{(1)}+O(t\norm u^2)$.
Consequently the integrand for $\cV(0)-\cV(u)$ is
\[
 \tfrac12\omega(X(tu),\tfrac{d}{dt}Y(tu))
 =\tfrac t2\sum_j w_j|u_j|^2\Im\tau_j(0)+O(t^2\norm u^3).
\]
The factor $1/4$ comes from integrating $t/2$ over $[0,1]$.

\step{A one-cusp calculation}
For a one-cusped manifold of cusp shape $\ii$ the linearization $v=\ii u$
gives $u=2\pi(q+\ii p)/(p^2+q^2)$. The actual solution differs
from this by $O(\norm{a}^{-2})$, since replacing $\tau(u)$ by
$\tau(0)$ in $2\pi\ii/(p+q\tau(u))$ changes the denominator by
$O(\norm a |u|)=O(1)$ and both denominators have size comparable
to $\norm a$. Thus the leading loss is
$\pi^2/(p^2+q^2)$ with error $O(\norm a^{-3})$.
Its approximate levels are circles. Being a circle alone does
not imply a uniform lattice point bound. Section~\ref{arcs}
will use the exact differential and the algebraic exponential graph.

\step{The positive tangent form}
At a point of the graph \eqref{graph}, a complex tangent vector has
the form $\delta z=(\xi_j,(Dv(u)\xi)_j)_j$. For $\xi\ne0$,
\begin{equation}\label{pos}
 \omega(\Re\delta z,\Im\delta z)
       =\Im\sum_j w_j\overline{\xi_j}(Dv(u)\xi)_j>0 .
\end{equation}
At $0$ the matrix is diagonal with positive imaginary parts. Strict
positivity persists on a smaller polydisc by compactness of the unit
sphere. Here $Dv$ is the complex matrix of partial derivatives
of $(v_j)$ with respect to $(u_i)$. The identity in \eqref{pos}
is just $\det((\Re s,\Re t),(\Im s,\Im t))=\Im(\bar s t)$
applied in every factor. If a tangent vector has zero real part,
the left side is zero and the vector must vanish. The real tangent
space and $E$ both have dimension $2n$, so the real-part map is
bijective. Define $Je$ to be the imaginary part of the unique
tangent vector with real part $e$. Multiplying $e+\ii Je$ by
$\ii$ gives another tangent vector $-Je+\ii e$. Uniqueness gives
$J(-Je)=e$, hence $J^2=-\id$. Formula \eqref{pos} says
$\omega(e,Je)>0$ for $e\ne0$.

For any nonzero real rows $a_j$, put $A:E\to\R^n$,
$(Ae)_j=a_j\cdot e_j$. The kernel $K$ is a product of lines, so
$\omega|_{K\times K}=0$. It follows from \eqref{pos} that
\begin{equation}\label{trans}
 (e,Je)\longmapsto (Ae,AJe)
 \quad\text{is injective, hence an isomorphism onto }\R^{2n}.
\end{equation}
Indeed, if $Ae=AJe=0$ then $e,Je\in K$ and $\omega(e,Je)=0$.
This forces $e=0$. The dimensions are the same, proving surjectivity.
After normalizing the rows to unit norm, the inverse is uniformly
bounded on any sufficiently small closed polydisc by continuity
and compactness of the space of directions.

\subsection{Small solutions for real coefficients}
Write $\rho_j=1/\norm{a_j}$ and $b_j=a_j/\norm{a_j}$ on finite rows.
For an unfilled cusp put $\rho_j=0$ and use any fixed $b_j\in S^1$.
Then all equations become
\begin{equation}\label{normalized}
 u_j=\frac{2\pi\ii\rho_j}{d_j(b,u)},\qquad
 d_j(b,u)=b_{j1}+b_{j2}\tau_j(u).
\end{equation}
This normalization puts an unbounded range of heights in a compact
set of parameters, including the complete structure.

\begin{lemma}\label{small}
There is a $\rho_*>0$ such that for $0\le\rho_j<\rho_*$ and all
unit directions the equations \eqref{normalized} have a unique solution
in a fixed small closed polydisc. This solution depends real analytically
on the parameters, including at zero reciprocal height. The same holds
if some of the $u_j$ are prescribed in the polydisc and only the other
equations are solved.
\end{lemma}
\begin{proof}
Choose the polydisc of radius $\epsilon$ so that the estimates above
hold on a neighborhood of its closure. In the maximum norm the functions
$1/d_j$ have a common Lipschitz bound $K$ in $u$, by the lower bound
$c_*$ and compactness. The right side of \eqref{normalized} maps the
closed polydisc of the unknown coordinates into its interior and
is a contraction when
\[
 2\pi\rho_*/c_*<\epsilon/2,\qquad 2\pi\rho_*K<1/2.
\]
These inequalities also work with any subset of variables prescribed.
The contraction theorem gives existence and uniqueness. Subtracting
the derivative of the contraction from the identity gives an invertible
operator, so the analytic implicit function theorem gives the asserted
dependence. The equations extend to nearby unrestricted real directions
and to negative $\rho_j$ close to zero.
\end{proof}
The \emph{long region} for real data is the open set in which every
finite height is greater than $1/\rho_*$. Later we keep the fixed
parameters in $0\le\rho_j\le\rho_0<\rho_*$, and take the counting
threshold strictly larger than $1/\rho_0$.

\section{Semialgebraic arcs in a volume level}\label{arcs}

In the definition of a semialgebraic set in Section~2 we allow
arbitrary real polynomial coefficients. A map is semialgebraic if its
graph is. A \emph{Nash arc}
is a real analytic semialgebraic map on an open interval. For example,
one can solve a system of polynomial equations near a point where the
implicit function theorem applies, then vary one free coordinate along
a small interval. The resulting arc is Nash. Indeed, inside sufficiently
small boxes the equations themselves describe the graph of the unique
solution.

We apply this terminology to the real coefficient pairs $(p_j,q_j)$.
Take the long filling region small enough in the coordinates $u$ for
all the conclusions of Section~\ref{geo} to hold. A level in coefficient
space consists of the tuples whose small solutions of \eqref{fill} give
one prescribed value of $\cV$. Any subset of the cusps may be kept
complete, and any of the remaining pairs may be held fixed at arbitrary
real values in the long filling region.

\begin{proposition}\label{noarc}
For each choice of these fixed data, every Nash arc of the remaining
finite real coefficient pairs in one volume level is constant.
\end{proposition}

\begin{proof}
Suppose that the coefficient pairs vary along a nonconstant Nash arc
with real parameter $t$ in a connected open interval. Write
$a_j=(p_j,q_j)$ for every finite pair, including the constant ones.
At a complete cusp use the auxiliary constant row $a_j=(p_j,q_j)=(1,0)$.
With $(Ae)_j=a_j\cdot e_j$ as in Section~\ref{geo}, the real and
imaginary parts of the filling equations are
\begin{equation}\label{lin}
       AX=0,\qquad AY=c,\qquad
       c_j=\begin{cases}
          2\pi &\text{at a finite pair},\\
          0 &\text{at a complete cusp}.
       \end{cases}
\end{equation}
For a complete cusp these two equations say $u_j=0$. The matrix $A$
depends on $t$, while $c$ is constant. The derivative of the left
side in the holonomy variables, with $t$ fixed, is the isomorphism
\eqref{trans}. Thus the small solution $(X(t),Y(t))$ is real analytic
by the implicit function theorem. The existence and uniqueness of
the small solution for all long data follow from Lemma~\ref{small}.
This lift is nonconstant because \eqref{den} recovers every finite
pair from it.

The difficulty is that constant volume gives just one equation
$\omega(X,Y')=0$ for the velocity of the lift. We will use \eqref{lin}
to rewrite this as a polynomial identity in the \emph{values} of
$X,Y$, with coefficients computed from $A,A'$. The main work is to
show that the identity still holds when $X$ and $Y$ are varied
independently in certain directions. For this we compare the algebraic
relations of the logarithms with those of their exponentials. The
last step uses positivity to show that the velocity is zero.

\step{1. Tangent spaces and rational linear relations}
Let $\mathcal L$ denote the full real manifold of pairs $(X,Y)$ in
\eqref{graph}, before any filling equations are imposed.
Flatten each of $X,Y$ into $2n$ real coordinates. Define
\[
 W_X=\bigcap_{\substack{d\in\Z^{2n}\\d\cdot X(t)\ \mathrm{constant}}}
                   \ker(d\cdot -)\ \subset E
\]
and define $W_Y$ in the same way. We are recording rational linear
relations \emph{along the whole arc}, up to additive constants.
A basis over $\Q$ of each relation space can be chosen with integer
entries by clearing denominators. Thus finitely many equations suffice.
Put
\[
 r=\dim W_X+\dim W_Y,\qquad
 b(t)=\dim A(t)W_X+\dim A(t)W_Y.
\]
Choose $t_0$ at which $b(t)$ is maximal and $a'(t_0)\ne0$.
Indeed a nonzero maximal minor stays nonzero on an open interval,
and an analytic nonconstant map cannot have zero derivative on
that whole interval. Write $X_0=X(t_0)$, $Y_0=Y(t_0)$,
$A_0=A(t_0)$ and $b=b(t_0)$. Define
\[
 S=T_{(X_0,Y_0)}\mathcal L\cap(W_X\times W_Y),\qquad s=\dim_\R S.
\]
The velocity $(X',Y')$ at $t_0$ belongs to $S$.
By \eqref{trans} the linear map
\begin{equation}\label{onto}
 (A_0\oplus A_0)|_S:S\longrightarrow A_0W_X\times A_0W_Y
\end{equation}
is injective, so $s\le b$. We will prove it is surjective.

\step{2. An upper bound for the logarithms}
Use the Taylor series at $t_0$ in the variable $h=t-t_0$, with
coefficients in $\C$. We may divide by nonzero series in the
Laurent series field $\C((h))$. Set
\[
 F=\C(h)(p_j,q_j,p'_j,q'_j:1\le j\le n).
\]
Every coefficient of the filling arc is algebraic over $\C(h)$.
Indeed its graph in the plane with first coordinate $h$ is
semialgebraic by projection and has empty interior. In any description
by polynomial signs, at each point of the graph some nonzero defining
polynomial must vanish, since otherwise all the signs would be
unchanged on a neighborhood. The product of the nonzero defining
polynomials vanishes on the graph. For an algebraic function $\alpha$
with minimal polynomial $P(h,Z)$ over $\C(h)$, differentiation gives
$\alpha'=-P_h(h,\alpha)/P_Z(h,\alpha)$. The denominator is nonzero
in the field by separability. Thus $F/\C(h)$ is algebraic.

Write the point $(X,Y)$ in the affine space
$(X_0+W_X)\times(Y_0+W_Y)$ using $r$ coordinates in fixed real bases.
Equation~\eqref{lin} becomes an affine linear system over $F$ in these
coordinates. A minor of order $b$ nonzero at $t_0$ is a unit in
$\C[[h]]$. Every larger minor vanishes identically by maximality of
$b$ and analyticity. The augmented system also has rank $b$,
since it has a solution in $\C((h))$ and extending fields preserves
matrix rank. Choose the indicated minor for elimination, taking the
empty minor to be one if $b=0$. This expresses the pivot coordinates
as affine functions of $r-b$ free coordinates $\xi_i$. Hence
\begin{equation}\label{logbound}
 F(X,Y)=F(\xi_1,\ldots,\xi_{r-b}),\qquad
                   \td_F F(X,Y)\le r-b .
\end{equation}
Here transcendence degree counts the maximal number of algebraically
independent elements over the indicated base field.

\step{3. A separate upper bound for the exponentials}
For $1\le k\le 2n$ let $Z_k=\exp(X_k+\ii Y_k)$.
In this step we first work in real coordinates on the smooth
semialgebraic graph $\Gamma$ of these multipliers from Lemma~\ref{nash}.
For each of the chosen integer basis relations
$d\cdot X=c_d$ and $e\cdot Y=c_e$, respectively, impose
\begin{equation}\label{expcons}
 \prod_k |Z_k|^{d_k}=\exp(c_d),\qquad
 \Im\left(\exp(-\ii c_e)\prod_k (Z_k/|Z_k|)^{e_k}\right)=0 .
\end{equation}
All coordinates are nonzero. Integer powers, absolute values and
the constant factors in these formulas give real analytic
semialgebraic equations. The exponential of the given arc satisfies
them. In the local logarithmic coordinates the left sides are
$\exp(d\cdot X)$ and $\sin(e\cdot Y-c_e)$, respectively.
Their differentials at the base point are $\exp(c_d)d\cdot\delta X$
and $e\cdot\delta Y$. Under the tangent identification induced by
local logarithms their joint kernel in $T\Gamma$ is precisely $S$.

Retain a maximal subcollection of these differentials independent
on $T\Gamma$ at the point, keeping the corresponding equations.
The implicit function theorem gives a smooth $s$-dimensional
submanifold of $\Gamma$ near the point containing the exponential
of the arc near $t_0$. Intersect with a sufficiently small Euclidean
ball. The resulting set is semialgebraic, being given by the graph,
the retained equations and the ball. The omitted equations need
only hold along the arc.

Its projection onto any $s+1$ real coordinates has empty interior.
For instance, cover it by countably many compact coordinate patches.
On each patch the projection is Lipschitz in the parameters, so
its image is covered by $O(\eps^{-s})$ balls of radius $O(\eps)$
and has $(s+1)$-dimensional measure zero.
The projection is semialgebraic, so the polynomial sign argument
of Step~2 yields a nonzero polynomial relation among any $s+1$
coordinates of $(\Re Z,\Im Z)$ along the arc. These identities hold
also for the Taylor series of the real coordinate functions.
On the real arc, $\exp(X_k)=|Z_k|$ and
$\exp(\ii Y_k)=Z_k/|Z_k|$ are algebraic over the field generated
by these coordinates. Consequently
\begin{equation}\label{expbound}
                  \td_\C\C(e^X,e^{\ii Y})\le s .
\end{equation}
Real and imaginary parts were taken before passing to Taylor series.

\step{4. Ax's theorem forces equality}
We use the one-variable power series consequence of Ax's theorem
\cite{Ax}, also stated in \cite[Theorem~5.8]{JO}. If
$f_1,\ldots,f_r\in h\C[[h]]$ are linearly independent over $\Q$, then
\[
 \td_{\C(h)}\C(h)(f_1,\ldots,f_r,e^{f_1},\ldots,e^{f_r})\ge r .
\]
For clarity, in $\C((h))$ with derivation $d/dh$ the constants
are exactly $\C$. Independence of these series implies independence
of their derivatives over $\Q$, since the series have zero constant
terms. The differential theorem gives the lower bound $r+1$
over $\C$ for $r>0$, as the derivation has rank one on this tuple.
Adjoining $h$ to the base costs at most one.

The rational rank modulo constants of the combined list $X,\ii Y$
equals $r$. Indeed any rational relation modulo constants splits
on the real interval into separate relations for $X$ and $Y$.
Identities of germs continue along the interval. Rational matrices
have the same rank over $\Q$ and over $\R$, giving the asserted
rank from the definition of $W_X,W_Y$. If $r=0$, the lift is
constant, already a contradiction. Otherwise choose $r$ independent
entries modulo constants and subtract their constant terms.
This changes their exponentials only by nonzero constant factors.
Since $F/\C(h)$ is algebraic, the lower bound persists over $F$.
Together with \eqref{logbound} and \eqref{expbound} this gives
\begin{equation}\label{chain}
 r\le\td_F F(X,Y,e^X,e^{\ii Y})
 \le\td_F F(X,Y)+s\le r-b+s\le r .
\end{equation}
In the middle inequality, extension of the base field cannot
increase the transcendence degree contributed by the exponentials.
Thus $s=b$, so \eqref{onto} is onto. Also $\td_F F(X,Y)=r-b$,
and the free coordinates in \eqref{logbound} are algebraically
independent over $F$.

\step{5. Specialization to an entire affine space}
Let $P(U,Z)$ be a polynomial in two vector variables with coefficients
in the ring $R_0=F\cap\C[[h]]$, and suppose $P(X,Y)=0$ as a series.
Here $Z$ is a new indeterminate. Substitute the affine
parametrization from Step~2. All its coefficients belong to $R_0$,
since the pivot minor is nonzero at $h=0$. The resulting polynomial
in the free coordinates vanishes at $(\xi_i)_i$. By algebraic
independence every coefficient vanishes in $F$ and hence in $R_0$.
Taking constant terms is a ring homomorphism on $R_0$.
The rank at $h=0$ is still $b$, with the same pivot positions,
so the specialized parametrization covers \emph{every} solution of
\begin{equation}\label{affine}
 U-X_0\in W_X,\quad Z-Y_0\in W_Y,\quad
                    A_0U=0,\quad A_0Z=c.
\end{equation}
In particular $P|_{h=0}$ vanishes on \eqref{affine}. If $r=b$, the
space is a single point and the same argument uses no free coordinates.
This step neither evaluates a field at a pole nor requires that
the points in \eqref{affine} come from hyperbolic structures.

\step{6. Vanishing of the velocity}
Set $k_j=(q_j,-p_j)$ and
$\alpha_j(U)=(U_j\cdot k_j)/(p_j^2+q_j^2)$.
When $AU=0$, $U_j=\alpha_j(U)k_j$, so
$\det(U_j,Z_j)=\alpha_j(U)a_j\cdot Z_j$.
Consider the bilinear polynomial
\[
 \mathcal B(U,Z)=\sum_j w_j\alpha_j(U)\,a'_j\cdot Z_j .
\]
Its coefficients belong to $R_0$ because all the denominators are
positive at $t_0$. Differentiating \eqref{lin} yields
$AX'=-A'X$ and $AY'=-A'Y$. Thus along the given arc
\[
 \mathcal B(X,Y)=-\sum_jw_j\alpha_j(X)\,a_j\cdot Y'_j
                =-\omega(X,Y')=0
\]
by \eqref{vol} and constant volume.

Evaluate all quantities at $t_0$ and omit the subscript.
Put $K=\ker A$. For $e\in W_X\cap K$ and $f\in W_Y\cap K$,
both $(X+e,Y)$ and $(X,Y+f)$ satisfy \eqref{affine}.
Apply Step~5 to $\mathcal B$ and subtract its value at $(X,Y)$.
This gives
\begin{align}
 0&=\mathcal B(e,Y)=-\omega(e,Y'),\label{orth1}\\
 0&=\mathcal B(X,f)=\mathcal B(f,X)=-\omega(f,X').\label{orth2}
\end{align}
The symmetry used in \eqref{orth2} holds because $X,f\in K$.
Both contributions at row $j$ equal
$w_j\alpha_j(X)\alpha_j(f)\,a'_j\cdot k_j$.

Since $Y'\in W_Y$, surjectivity in \eqref{onto} gives $(e,g)\in S$
with $Ae=0$ and $Ag=AY'$. Now $e,Y'-g\in K$, on which $\omega$
vanishes. Equation~\eqref{orth1} implies
$\omega(e,g)=\omega(e,Y')=0$. Tangent positivity \eqref{pos}
forces $(e,g)=(0,0)$ and hence $AY'=0$.
We may now take $f=Y'$ in \eqref{orth2}. This gives
$\omega(X',Y')=0$ by skew symmetry. The velocity is itself tangent,
so positivity again gives $X'=Y'=0$. Differentiating \eqref{den}
at every finite row yields $a'(t_0)=0$, a contradiction.
\end{proof}

Only the coefficient arc was assumed to be Nash. The argument proves
the required algebraic relations for the exponentials without assuming
that the logarithmic lift is semialgebraic.

\section{Uniform coordinates with some cusps fixed}\label{cond}
A source of difficulty is that after filling a few cusps one has
changed the geometry seen by all the others. We therefore solve
every equation on the original parent and keep the previously
chosen pairs as parameters. The constants in the next lemma must
remain valid even as the norms of those pairs go to infinity.

Fix a set $I$ of $m\ge1$ active cusps, meaning that these are the
pairs still free to be chosen and counted. All other rows will be treated
as parameters denoted collectively by $\lambda$. For each such row take
\[
  b_j\in S^1,\quad 0\le\rho_j\le \rho_0,\qquad
                    b_j\cdot z_j=2\pi\ii\rho_j .
\]
Positive $\rho_j$ gives the fixed pair $b_j/\rho_j$.
For $\rho_j=0$ this equation forces $u_j=0$ by \eqref{graph}.
In fact $b_{j1}+b_{j2}\tau_j(u)$ is nonzero, so multiplying it
by $u_j$ can give zero only at $u_j=0$. Several parameters
$(b_j,0)$ thus describe the same unfilled cusp, which is harmless
since these parameters are never counted. Denote the resulting compact product of circles and closed
intervals by $\Lambda_I$. Write $\ell=2m$ and
$x=(\Re u_j,\Im u_j)_{j\in I}\in\R^\ell$.

\begin{lemma}\label{uniform}
For $\rho_0$ sufficiently small and a uniform large height threshold, the
following assertions hold for every choice of the active set.
\begin{enumerate}[label=(\roman*)]
\item The fixed equations determine the remaining $u_j$ analytically in
$(\lambda,x)$ near $x=0$. The resulting volume $V_\lambda(x)$ is real
analytic there. On finitely many parameter neighborhoods all these
functions extend holomorphically in the complexified real variables to
fixed neighborhoods of the associated compact sets.
\item For finite active coefficients $a=(a_j)_{j\in I}$ write $x=x_\lambda(a)$
for the solution and $U_\lambda(a)=V_\lambda(x_\lambda(a))$.
The inverse coefficient map on the active rows has the form
\[
                  a=F_\lambda(x)=G_\lambda(x)/B_\lambda(x),
         \qquad B_\lambda(x)=\prod_{j\in I}D_j.
\]
The numerators and denominator are real analytic including at $x=0$.
Where all active $u_j\ne0$ and the coefficients are long,
$F_\lambda$ is a local real analytic diffeomorphism.
\item With uniform positive comparison constants,
\begin{equation}\label{loss}
  V_\lambda(0)-U_\lambda(a)
        \asymp \norm{x_\lambda(a)}^2
        \asymp\sum_{j\in I}\norm{a_j}^{-2}.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}

Lemma~\ref{small} with the active logarithms prescribed gives
analytic dependence and agrees on overlapping charts by uniqueness.
For real parameters that do not describe fillings, $V_\lambda(0)$
is simply a value of the analytic function.
Each real analytic chart extends to a complex neighborhood by its
power series. Here the two real coordinates of a complex number
are complexified as two independent variables. Taking smaller
charts with compact closures and a finite subcover gives the
neighborhoods in (i). We take their common small radius in $x$
and use only smaller closed sets there. This proves (i), including
the assertion for volume by composition.

\step{Recovering the coefficients}
On the active rows, (ii) follows from \eqref{den} with
\[
  G_{\lambda,j}=2\pi(-\Re v_j,\Re u_j)
                    \prod_{i\in I\setminus\{j\}}D_i .
\]
An empty product is one. These numerators remain analytic at the
origin. To check local invertibility let a tangent variation of $x$
have $\delta F_\lambda=0$. On each active row differentiate
$a_j\cdot z_j=2\pi\ii$. The summand $(\delta a_j)\cdot z_j$
vanishes, leaving $a_j\cdot\delta z_j=0$. On fixed rows one has
$b_j\cdot\delta z_j=0$ since the parameters are fixed.
All the rows are nonzero, so \eqref{trans} forces the entire
variation of $z$ to vanish. Its active $u$ components include
$\delta x$, hence the square real Jacobian of $F_\lambda$ is
invertible. Complexifying these real variables gives the same
Jacobian at that real point. This proves (ii).

\step{The stationary point and quadratic loss}
At a fixed row, $b_j\cdot X_j=0$ and
$b_j\cdot Y_j=2\pi\rho_j$. With the parameters held fixed,
$X_j$ and every variation of $Y_j$ lie in the one-dimensional
kernel of $b_j$. That row contributes zero to \eqref{vol}.
At $x=0$ all active rows have $u_j=v_j=0$, so their $X_j$ are
zero. This proves $d_x V_\lambda(0)=0$ even if the fixed rows
are incomplete.

When all fixed $\rho_j=0$, the fixed $u_j$ vanish for every $x$.
By \eqref{vol2} the Hessian of $V_\lambda$ at zero is block
diagonal with blocks $-w_j\Im\tau_j(0)\id_2/2$ on active rows.
By continuity and compactness of the direction parameters and the
unit sphere in $x$, shrinking $\rho_0$ and the radius if necessary,
we have $c\|\xi\|^2\le -D_x^2V_\lambda(x)[\xi,\xi]\le C\|\xi\|^2$
for uniform $0<c<C$. Integrating the second derivative along
the segment $tx$ gives
\[
 V_\lambda(0)-V_\lambda(x)
 =\int_0^1 (1-t)\bigl(-D_x^2V_\lambda(tx)[x,x]\bigr)\,dt.
\]
This lies between $c\norm{x}^2/2$ and $C\norm{x}^2/2$.
Finally $\norm{x}^2=\sum_{j\in I}|u_j|^2$ and each $|u_j|$ is
comparable to $\norm{a_j}^{-1}$. This gives (iii). There are
only finitely many active sets, so the smaller radii and thresholds
can be chosen to work for all of them.
\end{proof}

\section{Counting fillings in a fixed range of powers}\label{balanced}

Fix an active set $I$ with $m\ge1$ cusps, put $\ell=2m$, and fix an
integer $A_0\ge1$. For $H$ large we count tuples $a\in\R^\ell$ on one
volume level subject to
\[
             H\le \norm{a_j}\le H^{A_0}\qquad(j\in I).
\]
We will impose an arithmetic condition on the tuples below.
The two ends of this interval serve different purposes. The lower
bound puts \emph{all} the lifts $x_\lambda(a)$ in a single ball of
radius $O(H^{-1})$. There we can approximate bounded holomorphic functions to
accuracy $O_k(H^{-k})$. The upper bound controls the price of
clearing denominators in $a=G_\lambda(x)/B_\lambda(x)$.

Here is the idea of the count. Three points in the plane lie on a
line if the determinant with rows $(1,p,q)$ vanishes. For integral
points we need only bound its absolute value strictly below one.
We will use all monomials up to a suitable degree in place of
$1,p,q$. Vanishing of the resulting determinants gives one polynomial
equation, which still allows many points. We then repeat the argument
on the set cut out by that equation. At each step the key question
is how many independent functions are needed to approximate the
monomials on the volume level.

\subsection{Uniform analytic approximation on a shrinking ball}

On a coordinate $s$-plane, restricting a Taylor polynomial of degree
$<k$ leaves only $\binom{k+s-1}{s}$ possible monomials, whatever the
ambient dimension. Even some singular sets admit a similar count.
On the union of the two axes in $\C^2$, every monomial involving both
variables vanishes. The constant and the positive powers of each
variable give just $2k-1$ monomials of degree $<k$.
We need this type of estimate when the equations vary, including
parameters at which the dimension of their zero set jumps.

Let $\Omega\subset\C^\ell$ be an open neighborhood of $0$ and
$\Lambda$ an open set of complex parameters. A complex analytic
family here is an analytic subset $\mathcal X\subset\Omega\times\Lambda$,
locally the common zero set of holomorphic functions of $(x,\eta)$.
Write
\[
       X_\eta=\{x\in\Omega:(x,\eta)\in\mathcal X\}.
\]
An irreducible analytic set cannot be written as the union of two
proper analytic subsets. The irreducible components of a fiber are
its maximal irreducible analytic subsets. We use the basic structure
theorem for complex analytic sets. The components form a locally
finite covering, and a component of dimension $t$ has a dense open
part which is a complex manifold of dimension $t$
\cite[Ch.~II, (5.3)]{Dem}. Thus even near a singular point on such a component one
finds smooth pieces of dimension $t$. All dimensions of complex
analytic sets below are complex dimensions.

Fix an integer $s\ge0$. Let $X_\eta^{\le s}$ be the union of the
components of $X_\eta$ of dimension at most $s$. The components are
taken \emph{after} fixing the parameter. In the example preceding
\cite[Proposition 7]{BN}, the equation
$\eta_1 x=\eta_2$ in one variable gives a point for $\eta_1\ne0$
if the solution lies in $\Omega$, but gives all of $\Omega$ for
$\eta_1=\eta_2=0$. For $s=0$ the point is retained and the latter
fiber contributes nothing. We seek estimates uniform as the
parameters of the point fibers approach $(0,0)$.

\step{The external input}
We state the fixed-center form of the uniform decomposition theorem
of Binyamini--Novikov \cite[Definition~4 and Theorem~2]{BN}.
Choose a compact set $K_\eta\subset\Lambda$ and an open neighborhood
$\Omega'$ of $0$ with compact closure in $\Omega$. Apply their theorem
to the family restricted to $\Omega'\times\Lambda$, with compact set
$\{0\}\times K_\eta$ and dimension cutoff $s$. The center $0$ need
not belong to $X_\eta$. There are constants $b>0$, $C>0$ and $E>0$
such that for each $\eta\in K_\eta$ one can choose
\begin{itemize}
\item linear coordinates $\zeta$ centered at $0$ and a
polydisc $\Delta$ in these coordinates, centered at $0$, containing
the ball of radius $b$ and contained in $\Omega'$,
\item a set $\mathcal M$ of multi-indices in
$\Z_{\ge0}^{\,\ell}$, closed under decreasing any coordinate, and an
integer $0\le t\le s$,
\end{itemize}
with the following properties. For a multi-index $\beta$ write
$|\beta|=\sum_i\beta_i$ and $\zeta^\beta=\prod_i\zeta_i^{\beta_i}$.
When $t>0$ the number of indices in $\mathcal M$ of degree $j$
is at most $E\binom{j+t-1}{t-1}$ for every $j\ge0$. When $t=0$
the entire set has at most $E$ elements. Every $f$ holomorphic
on a neighborhood of $\overline\Delta$ admits a decomposition on
$\Delta$ with holomorphic remainder $Q_f$ such that
\[
 f=\sum_{\beta\in\mathcal M} c_\beta\zeta^\beta+Q_f,\qquad
 Q_f|_{X_\eta^{\le s}\cap\Delta}=0,\qquad
 \sup_{\Delta}|c_\beta\zeta^\beta|\le C\sup_{\Delta}|f|.
\]
The series converges inside the polydisc. The two polydiscs in that theorem are equal here. The use of $\Omega'$
ensures $\overline\Delta\subset\Omega$. An irreducible component
may split when restricted to an open subset, but each resulting
piece has the original dimension. Thus the restriction retains
the part of $X_\eta^{\le s}$ inside $\Delta$.

In the terminology of \cite{BN}, $\mathcal M$ is the monomial
co-ideal, $t$ its dimension, and the bounds above are (20)--(22)
of that paper. We use the upper bounds in part~(2) of the theorem.
For finitely many decomposition data one takes the maximum of each
upper bound and the minimum of the inner radii. The decomposition amounts to discarding a function
that vanishes on the relevant part of the fiber. Its advantage over
choosing local coordinates separately near each smooth point is that
the ball and the bounds remain uniform even as the fiber degenerates.
For a fixed $\eta$ the \emph{same} $\zeta,\Delta,\mathcal M$ work for
every $f$. Only the coefficients and the discarded function have to
be chosen anew.

\begin{lemma}\label{division}
Fix $C_0>0$. For every integer $k\ge1$ and $\eta\in K_\eta$ there
is a complex linear space of polynomials in $x$ of dimension at most
$C_{\mathrm{dim}}(k+1)^s$ with the following property. Every holomorphic function
$f$ bounded by $1$ on $\Omega$ has an approximant $P$ in this space
satisfying
\[
 |f(x)-P(x)|\le C_k H^{-k}\qquad
 (x\in X_\eta^{\le s},\ \norm{x}\le C_0/H)
\]
for all sufficiently large $H$. For $s=0$ the number of isolated
points of a fiber in a common ball about $0$ is uniformly bounded.
The dimension constant $C_{\mathrm{dim}}$ is
independent of $k,\eta,H$, and the error constant $C_k$ is uniform
in $\eta,H$.
\end{lemma}
\begin{proof}
Take the span of $\zeta^\beta$ with $\beta\in\mathcal M$ and
$|\beta|<k$. For $t>0$ its dimension is bounded by
\[
 E\sum_{j=0}^{k-1}\binom{j+t-1}{t-1}
     =E\binom{k+t-1}{t}\le C_{\mathrm{dim}}(k+1)^s .
\]
The equality counts monomials in $t$ variables of total degree
less than $k$, first by their degree and then all at once.
For $t=0$ the bound $E$ suffices.

The inclusion $\overline\Delta\subset\Omega$ allows us to decompose
$f$. Take $P$ to be the sum of the indicated terms. Set
$\theta=2C_0/(bH)$ and take $H$ so large that $\theta\le1/2$.
If $\norm{x}\le C_0/H$, then $\norm{x/\theta}\le b/2$, so $x/\theta$
lies in $\Delta$. By linearity of the coordinates,
\[
 |c_\beta\zeta(x)^\beta|
   =\theta^{|\beta|}|c_\beta\zeta(x/\theta)^\beta|
   \le C\theta^{|\beta|}.
\]
On the indicated components $Q_f$ vanishes. For the tail it is
enough even to count all monomials in the ambient $\ell$ variables.
Thus
\[
 |f(x)-P(x)|\le
 C\theta^k\sum_{h=0}^\infty
          \binom{k+h+\ell-1}{\ell-1}2^{-h}\le C_k H^{-k}.
\]
The series converges because the binomial coefficient grows at most
polynomially in $h$ for fixed $k,\ell$. We needed the sharper count
in dimension $s$ only for the retained terms.

When $s=0$ the full decomposition uses at most $E$ monomials.
Take any finite set of isolated points of that fiber in the ball of radius $b$.
Restrictions of all polynomials to these points lie in the span of
those monomials. They realize all values on the finite set. Indeed,
for a chosen point multiply affine functions, one for each other
point, with value one at the chosen point and zero at that other
point. The resulting polynomial gives the indicator of the chosen
point. Hence there are at most $E$ points, as in \cite[Example~5]{BN}.
\end{proof}

\subsection{The determinant estimate}

For a finite set $\mathcal P\subset\R^\ell$, form the evaluation matrix
\[
       \big(a^\alpha\big)_{a\in\mathcal P,\ |\alpha|\le D}.
\]
The constant monomial is included. In $a^\alpha$ we use the $\ell$
individual real entries of the tuple $a$, whereas $a_j$ denotes the
pair at cusp $j$. Write $(\ast_D)$ for the condition that every
square minor is zero or has absolute value at least one. Integral
tuples satisfy it since the determinant of an integer matrix is an
integer. The condition passes to any subset of the points. It also
controls every minor obtained by retaining only monomials in a
subset of the coordinates. For a fixed number of points it consists
of finitely many closed conditions on real variables, a feature
that will be used in Lemma~\ref{stable}.

\begin{proposition}\label{exact}
For each $A_0$ and nonempty active set there are positive integers $D,N$ and
a real $H_0$ such that the following holds uniformly in $\lambda$.
If $H\ge H_0$, $\mathcal P$ satisfies $(\ast_D)$, every active
pair in every tuple has height in $[H,H^{A_0}]$, and $U_\lambda$ is
constant on $\mathcal P$, then $\#\mathcal P\le N$.
\end{proposition}
\begin{proof}
Assume $\mathcal P$ is nonempty and denote its common volume by $v$.
We will partition it into a bounded number of groups, successively
adding polynomial equations on each group. At a stage with $r$ free
coordinates we have $\ell-r$ equations
\[
              P_1(a)=\cdots=P_{\ell-r}(a)=0
\]
of degrees at most $D_0$, whose differentials are linearly independent
at every point of the group. The polynomials can depend on the points.
The integer $D_0\ge1$ is already fixed when the stage begins.
Initially $r=\ell$, there are no equations, and we take $D_0=1$.
We stop at $r=1$. For $r>1$ we pass from $r$ to $r-1$.

\step{Step 1. Choose free coordinates}
At each point, some $\ell-r$ columns of the Jacobian of the $P_i$ form
an invertible square matrix. Let $\pi$ project onto the remaining
$r$ coordinates. The map
\[
          a\longmapsto (P_1(a),\ldots,P_{\ell-r}(a),\pi a)
\]
then has invertible derivative. Partition the points by one such choice,
breaking ties in a fixed order. This gives at most $\binom{\ell}{r}$
parts. Work with a nonempty part and its fixed $\pi$.
Locally near each of its points, $y=\pi a$ gives coordinates on the
polynomial zero set. The neighborhoods can have arbitrarily small
radii. We will use them only to check dimensions.

\step{Step 2. Build one analytic family}
At a point with lift $x=x_\lambda(a)$ we have $a=G_\lambda(x)/B_\lambda(x)$.
The quotient may have poles near $0$, so we clear denominators.
In the complexification of the $\ell$ real variables $x$ consider
\begin{equation}\label{family}
 \begin{aligned}
 V_\lambda(x)-v&=0,\\
 B_\lambda(x)^{D_0}P_i\big(G_\lambda(x)/B_\lambda(x)\big)&=0
                    &&(1\le i\le \ell-r).
 \end{aligned}
\end{equation}
Each term $c_\alpha a^\alpha$ in a polynomial contributes the
holomorphic expression
$c_\alpha B_\lambda^{D_0-|\alpha|}G_\lambda^\alpha$.
In particular \eqref{family} is defined even on $B_\lambda=0$.
Complexification here means extending the convergent real power
series in the real and imaginary parts of the $u_j$, treating those
parts as independent variables.

We check compactness and the domain of holomorphy before applying
Lemma~\ref{division}. Divide each $P_i$ by the Euclidean norm of its
coefficient vector, listing all monomials of degree at most $D_0$.
The norm is nonzero by independence of the differentials. Scaling
preserves the zero set and independence, and the new vectors lie on
compact unit spheres. By Lemma~\ref{uniform}(i) we may cover the
fixed parameters $\lambda$ by finitely many compact pieces in analytic
charts. On each piece $V_\lambda,G_\lambda,B_\lambda$ extend to a
product of a fixed complex neighborhood of $x=0$ and a complex
neighborhood of the piece. Shrink these neighborhoods slightly so
the functions are bounded there, and increase the lower bound on $H$
so every lift lies in the resulting $x$-neighborhood. All relevant
$v$ therefore lie in a fixed compact interval.

Take $\eta$ to consist of $\lambda,v$ and the normalized polynomial
coefficients. Allow $v$ and the coefficients to vary in open complex
neighborhoods of their compact ranges. Equations \eqref{family} are
jointly holomorphic in $x,\eta$. This gives precisely the analytic
families of the lemma, one for each of finitely many charts.
Their definitions use only the old degree bound $D_0$. No bound on
the size of a nonzero Jacobian minor has been imposed.

\step{Step 3. Check the dimension at a counted point}
Fix $a^*$ in the part and let $x^*=x_\lambda(a^*)$.
Here $B_\lambda(x^*)\ne0$ by \eqref{den}. The real derivative of
$F_\lambda=G_\lambda/B_\lambda$ at $x^*$ is invertible by
Lemma~\ref{uniform}(ii). Its complex extension has the same
Jacobian matrix at that point and hence a holomorphic local inverse.
Near $x^*$ the factor $B_\lambda^{D_0}$ is nonvanishing. Thus,
omitting the volume equation in \eqref{family}, we obtain precisely
the polynomial zero set in the local coordinates $a=F_\lambda(x)$.
Step 1 and the implicit function theorem identify this set locally
with a ball in $\C^r$ with coordinates $y=\pi a$. Its real part
is parametrized by a real ball in $\R^r$.

Suppose $V_\lambda-v$ vanished identically on this local complex
manifold. Then $U_\lambda=v$ on the corresponding real polynomial
manifold near $a^*$. Indeed, the local inverse on real points is
$x_\lambda(a)$ by uniqueness of the small solution. The inverse
$y\mapsto a(y)$ of the coordinate projection on this real manifold
is Nash. To see this, choose small boxes for $y$ and the remaining
coordinates in which the implicit function theorem gives a unique
solution for each $y$. The graph is cut out in these boxes by the
polynomial equations and $\pi a=y$, so is semialgebraic, and the
implicit solution is real analytic. Since $r\ge1$, we can vary one
coordinate of $y$ along a short open segment. The resulting arc
$a(y)$ is nonconstant because its projection is the segment.
It stays in the open long filling region if $H_0$ exceeds that
region's threshold, even when $a^*$ lies on a boundary of our
height interval. This contradicts Proposition~\ref{noarc}.

It follows that every component of the fiber of \eqref{family}
through $x^*$ has dimension at most $r-1$. Indeed, a component of
dimension at least $r$ would have a smooth piece of that dimension
arbitrarily near $x^*$ inside the complex $r$-ball above. Its
dimension would have to equal $r$, so by the inverse function
theorem the piece would contain an open subset of that ball.
The holomorphic volume equation would vanish on the ball by the
identity theorem. This argument works even at a critical point
of the restricted volume. In the notation of Lemma~\ref{division},
all counted lifts belong to $X_\eta^{\le r-1}$. Components elsewhere,
including any introduced by clearing denominators at $B_\lambda=0$,
may have larger dimension.

If $r=1$, these lifts are isolated. Lemma~\ref{division} with $s=0$
bounds their number in a fixed ball about zero, uniformly in the
parameters. All lifts lie in that ball for large $H$ by \eqref{den}.
Distinct tuples have distinct lifts by Lemma~\ref{uniform}(ii).
This ends the count for this part. Assume $r\ge2$ from now on.

\step{Step 4. A lower bound for a nonzero determinant}
Choose a trial degree $d\ge1$. The $\mu=\binom{d+r}{r}$ monomials
$y^\alpha$ with $|\alpha|\le d$ form a basis for the space of
polynomials of degree at most $d$ in $r$ variables. If the part
has at least $\mu$ points, take any $\mu$ of them, say
$a^{(1)},\ldots,a^{(\mu)}$, and put
\[
  x_i=x_\lambda(a^{(i)}),\qquad
  T_{i,\alpha}=(\pi a^{(i)})^\alpha \qquad(|\alpha|\le d).
\]
For $D\ge d$, $T$ is a square submatrix of the original evaluation
matrix, since $\pi$ only selects coordinates. Hence $(\ast_D)$
gives $|\det T|\ge1$ if $\det T\ne0$. This is the only place where
we need the arithmetic assumption.

Multiply row $i$ by $B_\lambda(x_i)^d$ to obtain $\widetilde T$.
Its columns now evaluate the holomorphic functions
\[
 f_\alpha(x)=B_\lambda(x)^{d-|\alpha|}
                       \big(\pi G_\lambda(x)\big)^\alpha .
\]
Their suprema on the fixed complex neighborhoods are bounded by
a common $M_d\ge1$ since the factors are bounded there.
On the real lifts, \eqref{den} gives
$|u_j|\asymp\norm{a_j}^{-1}$ and $D_j\asymp |u_j|^2$.
Indeed $\Im\tau_j$ stays between two positive constants on the
small real domain. Thus
\[
 \norm{x_i}\le C_0/H,\qquad
 |B_\lambda(x_i)|=\prod_{j\in I}D_j(x_i)
                  \ge c_0 H^{-2mA_0}.
\]
Here we used $\norm{a_j}\ge H$ for the first inequality and
$\norm{a_j}\le H^{A_0}$ for the second. By row scaling, if
$\det T\ne0$ then
\begin{equation}\label{lower}
 |\det\widetilde T|
 =|\det T|\prod_{i=1}^{\mu}|B_\lambda(x_i)|^d
 \ge c_0^{d\mu}H^{-2mA_0d\mu}.
\end{equation}

\step{Step 5. An upper bound from approximation}
Apply Lemma~\ref{division} to $f_\alpha/M_d$ with $s=r-1$ and
an integer $k$ to be specified. All the $x_i$ lie in the same
ball of radius $C_0/H$ and on the indicated part of the same fiber.
After multiplying back by $M_d$, evaluate the approximating
polynomials at $x_1,\ldots,x_\mu$. This writes
$\widetilde T=T_0+R$, where
\[
 \rank T_0\le C_{\mathrm{dim}}(k+1)^{r-1},\qquad
              \max_{i,\alpha}|R_{i,\alpha}|\le M_d C_k H^{-k}.
\]
For the rank bound, evaluation at the $\mu$ points is a linear
map from the common approximating space to $\C^\mu$. Every column
of $T_0$ belongs to its image.

We aim to make $\rank T_0\le\mu/2$. Then at least half the columns
in every surviving term of the determinant expansion must come
from $R$. Each contributes a factor $H^{-k}$. To beat
\eqref{lower} we therefore want $k/2>2mA_0d$. Choose
\[
                   k=(4mA_0+2)d .
\]
With this choice the rank bound is at most a constant times
$d^{r-1}$, whereas $\mu\ge d^r/r!$. In particular we can now
\emph{fix} $d$ large enough that $C_{\mathrm{dim}}(k+1)^{r-1}\le\mu/2$.
The crucial point is that $C_{\mathrm{dim}}$ came from
the family in Step 2 before $d$ was chosen. The constants $M_d$
and $C_k$ may grow arbitrarily fast with these degrees.

For completeness, expand the determinant by multilinearity in
the columns. Among the $2^\mu$ terms, any containing more than
$\mu/2$ columns of $T_0$ vanishes by linear dependence. For $H\ge1$
the entries of $T_0$ are bounded by $L=M_d(1+C_k)$ and those of
$R$ by $LH^{-k}$. A determinant with $q$ error columns is at most
$\mu!L^\mu H^{-kq}$ in absolute value by the permutation formula.
Consequently
\[
 |\det\widetilde T|\le 2^\mu\mu!L^\mu H^{-k\mu/2},\qquad
       \frac{k\mu}{2}-2mA_0d\mu=d\mu>0 .
\]
Together with \eqref{lower} a nonzero determinant would imply
$H^{d\mu}\le 2^\mu\mu!L^\mu c_0^{-d\mu}$. Increasing the threshold
on $H$ rules this out uniformly.

Thus every choice of $\mu$ rows gives determinant zero. The matrix
with \emph{all} the rows of our part and these $\mu$ columns
has rank $<\mu$, also when there are fewer than $\mu$ rows.
Its entries are real, so a nonzero real vector in its kernel gives
a polynomial
\[
             Q(y)=\sum_{|\alpha|\le d} q_\alpha y^\alpha
\]
which is nonzero as a polynomial and vanishes at every projected
point of the part.

\step{Step 6. Add an independent equation}
The gradient of $Q$ might vanish at some of these points. For
example, $Q(y)=y_1^2$ has zero gradient along its whole zero set,
but its first derivative $2y_1$ cuts out that set with nonzero
gradient. At each projected point $y^*$ take a multi-index
$\alpha$ of smallest total order such that
$\partial^\alpha Q(y^*)\ne0$. Such an index exists by the finite
Taylor expansion of the nonzero polynomial at $y^*$, and its order
is between $1$ and $d$ since $Q(y^*)=0$. Choose $i$ with
$\alpha_i>0$, and set $S=\partial^{\alpha-\mathbf e_i}Q$, with
$\mathbf e_i$ the $i$th unit vector. Then
\[
       S(y^*)=0,\qquad \partial_i S(y^*)\ne0 .
\]
Split the part according to the choice of $(\alpha,i)$, with
at most $r\binom{d+r}{r}$ possibilities. In each resulting group
append $S(\pi a)=0$. Its differential is a nonzero linear
combination of the free coordinate differentials, which together
with the old equation differentials form a basis by Step 1.
Thus all $\ell-r+1$ equation differentials are independent at every
point of this group. The new degree bound is $\max(D_0,d)$.

\step{Step 7. Fix the constants before choosing points}
Start with $E_\ell=1$. For $r=\ell,\ell-1,\ldots,2$ use $D_0=E_r$
in Steps 1--6. Take common approximation bounds over the finitely
many charts and projections, choose $d_r$ in Step~5, and then
choose a sufficient height threshold $T_r$. Put
$E_{r-1}=\max(E_r,d_r)$. At $r=1$ apply Steps 1--3 with old degree
$E_1$. Let $N_1\ge1$ be an integer bound per part from the isolated
point estimate and $T_1$ a sufficient threshold. We may take
\[
 D=E_1,\qquad H_0=\max_{1\le r\le \ell}T_r,\qquad
 N=\ell N_1\prod_{r=2}^\ell\left[\binom{\ell}{r}\,r\binom{d_r+r}{r}\right].
\]
Indeed $D$ covers every minor used in Step~4. The product counts
the successive choices in Steps 1 and 6, and the last coordinate
projection has at most $\ell$ choices. None of these constants depends
on the common volume, the points, or the values of the fixed rows.
\end{proof}

\begin{remark}
Two different dimensions enter Step 5. The $r$ free coordinates
supply $\binom{d+r}{r}$ columns, of order $d^r$. Exclusion of Nash arcs reduces the
dimension relevant to approximation to at most $r-1$. The shrinking
ball makes this difference useful at a fixed degree, since every
extra order of approximation already supplies a factor $H^{-1}$.
\end{remark}

\section{Simultaneous fillings at arbitrary heights}\label{scales}

Consider heights $h_1\le h_2$ coming from $(k,1)$ and $(k^k,1)$.
For every fixed $A$, eventually $h_2>h_1^A$, so no interval
$[H,H^A]$ contains both heights. By Lemma~\ref{uniform}, leaving
the second cusp complete changes the volume by $O(h_2^{-2})$.
Even when the final volumes coincide, the volumes with this cusp
left complete may differ. We first prove that allowing a sufficiently
small error preserves the count in Proposition~\ref{exact}.

\begin{lemma}[A short interval of volumes]\label{stable}
For every nonempty active set $I$ and every integer $A\ge1$ there
exist $B>0$, $N\in\Z_{>0}$ and $H_1$ such that for every $H\ge H_1$,
every common fixed parameter $\lambda$ and every $v\in\R$, at most
$N$ integral tuples satisfy
\begin{equation}\label{window}
  H\le\norm{a_j}\le H^A\quad (j\in I),\qquad |U_\lambda(a)-v|\le H^{-B}.
\end{equation}
\end{lemma}
\begin{proof}
Choose $D,N,H_0$ from Proposition~\ref{exact} with $A_0=A$.
We will compare $N+1$ tuples simultaneously. Keeping the determinant
conditions on real points is crucial. The integers themselves do not
form a semialgebraic set, while arbitrary real points on a single
level need not be isolated.

Put $t=1/H$ and choose $0<t_0\le\min(1/H_0,\rho_0,1/2)$.
For $0<t\le t_0$, write each of the $N+1$ real tuples in normalized form
\[
 a_j^{(i)}=b_j^{(i)}/\rho_j^{(i)},\qquad b_j^{(i)}\in S^1,\quad
 t^A\le \rho_j^{(i)}\le t,\qquad 0\le i\le N,\quad j\in I .
\]
Use one common $\lambda\in\Lambda_I$ as in Section~\ref{cond}. Require every two tuples to have Euclidean
distance at least one, and impose $(\ast_D)$ on their evaluation matrix.
There are only finitely many minors since $D,N$ are already fixed.

Each minor is a quotient $P/Q$ of polynomials in the displayed
coordinates with $Q$ a product of reciprocal heights, positive for
$t>0$. Its being zero or of absolute value at least one is equivalent to
\[
                       P^2(P^2-Q^2)\ge0.
\]
Similarly square the distance inequalities and clear their positive
denominators. Keep all these closed polynomial conditions and now
allow $0\le t\le t_0$. This defines a compact semialgebraic set $K$.
Extra configurations at $t=0$ cause no difficulty. Only for $t>0$
will we recover the original coefficients by division.

Let $W_i$ be the volume function evaluated by solving
\eqref{normalized} for the $i$th tuple and the common fixed parameters.
This definition works also at $t=0$. By Lemma~\ref{small}, each $W_i$
extends real analytically near every point of $K$. Set
\[
                  f=\sum_{i=1}^{N}(W_i-W_0)^2 .
\]
For $t>0$ a zero of $f$ would give $N+1$ distinct points on one
level satisfying every hypothesis of Proposition~\ref{exact}.
Thus $f^{-1}(0)\subseteq t^{-1}(0)$ on $K$.

The {\L}ojasiewicz inequality of Bierstone and Milman
\cite[Theorem~6.4]{BM} says that for subanalytic functions $f,g$
with compact graphs and $f^{-1}(0)\subseteq g^{-1}(0)$ there are
$c,\nu>0$ with $|f|\ge c|g|^\nu$. Here the graphs of $f$ and $g=t$
on $K$ are compact by continuity and locally semianalytic by the
analytic extensions and the polynomial conditions. In particular
they are subanalytic. It follows that
\begin{equation}\label{spread}
                              f\ge c t^\nu \quad\text{on }K .
\end{equation}
If $K$ is empty there is nothing to prove. Otherwise choose an integer
$B$ with $2B>\nu$. Any $N+1$ distinct integral solutions of
\eqref{window} satisfy the distance and minor conditions, so they give
a point of $K$. There $|W_i-W_0|\le2t^B$, implying
$c t^\nu\le4Nt^{2B}$, impossible for all sufficiently small
positive $t$. This chooses $H_1$ independently of $\lambda$ and $v$.
\end{proof}

The estimate \eqref{spread} concerns the spread of a whole configuration.
It permits exact coincidences between some of its members.

\subsection{Induction on the number of varying cusps}
\begin{proof}[Proof of Theorem~\ref{local}]
We prove a stronger uniform assertion. At $m$ active cusps count
all signed nonzero integral rows of height at least $L$ with
$U_\lambda(a)=v$, allowing arbitrary common fixed parameters $\lambda$
on the other cusps. The bound $C_m$ must be independent of $\lambda$
and $v$. This allows us to fix a partial choice and then count its
extensions. For $m=0$ put $C_0=1$.

\step{A scale shared by the level}
Let $c_1,C_1'$ be uniform positive constants in \eqref{loss} comparing
the loss to the sum of reciprocal squared heights. Fix the active set
and an ordering $h_1\le\cdots\le h_m$ of the heights, breaking ties
by cusp index. For a nonempty level with $m\ge1$ put
$\delta=V_\lambda(0)-v$. Then
\[
 c_1 h_1^{-2}\le\delta\le m C_1'h_1^{-2}.
\]
In particular $\delta>0$. Define
\begin{equation}\label{commonscale}
 H=\sqrt{c_1/\delta},\qquad
 H\le h_1\le R H,\qquad R=\sqrt{n C_1'/c_1},
\end{equation}
where $n$ is the total number of flexible cusps. The same $H$ works
for every tuple in this level with the given fixed data.

\step{Choosing the exponents and the threshold}
Set $A_1=2$. Once $A_j$ is fixed, use Lemma~\ref{stable} on the
first $j$ cusps with $A=A_j$, leaving the later active cusps complete.
Write $B_j,N_j,T_j$ for its exponent, count and height threshold.
For $j<m$ choose an integer $A_{j+1}$ with
\begin{equation}\label{powers}
             A_{j+1}>A_j,\qquad 2A_{j+1}>B_j+1.
\end{equation}
The exponent $B_{j+1}$ is only chosen after $A_{j+1}$.
There are finitely many active sets and orders, so we can make all
these choices before counting any tuples. Let $T$ exceed all the
resulting $T_j$ and $\max(1,R,nC_1')$. Now choose $L>1/\rho_0$
large enough for Lemma~\ref{uniform}, geometric filling and $L\ge RT$.
Then \eqref{commonscale} ensures $H\ge T$ on every nonempty level,
even at later stages of the induction. The compact parameter set
on which the estimates were proved does not shrink with this choice
of $L$.

\step{Separating the first group of coefficients}
Assume the assertion for fewer than $m$ active cusps.
For each tuple take the first $j<m$ with $h_{j+1}>H^{A_{j+1}}$,
or $j=m$ if no such index exists. Since $h_1\le RH\le H^2$,
the first $j$ rows all satisfy
\[
                     H\le h_i\le H^{A_i}\le H^{A_j}.
\]
Let $W$ be their volume function value with the remaining active
cusps complete and the original $\lambda$ unchanged. For $j<m$,
regard the chosen first $j$ rows as additional fixed parameters.
They belong to the allowed compact set because $1/h_i\le 1/L<\rho_0$.
The value at zero of the remaining variables is $W$ by uniqueness
in Lemma~\ref{small}. Applying \eqref{loss} to these remaining rows gives
\begin{equation}\label{drop}
 0\le W-v\le C_1'\sum_{i>j}h_i^{-2}
        \le n C_1'H^{-2A_{j+1}}\le H^{-B_j}.
\end{equation}
The penultimate inequality uses the height order, and the last uses
\eqref{powers} and $H\ge T$. For $j=m$ simply take $W=v$.

\step{Counting and extending}
For fixed $j$, all possible initial $j$-tuples have values $W$
in the same interval \eqref{drop} (or $W=v$ for $j=m$).
In applying Lemma~\ref{stable} their fixed parameters are identical,
namely $\lambda$ and complete later rows with direction $(1,0)$
and reciprocal height zero. Hence there are at most $N_j$ choices.
Fix each such choice in turn. The induction hypothesis, now applied
with this choice included in the fixed parameters, bounds its
extensions by $C_{m-j}$. For the prescribed order the total is at most
$\sum_{j=1}^m N_j C_{m-j}$. Sum over at most $m!$ orders and take
the maximum over the finitely many active sets of size $m$.
This proves the strengthened assertion.

Finally sum over the at most $2^n$ choices of the finite rows and
keep all other cusps complete. At primitive integral data the volume
function is the hyperbolic filling volume by Appendix~\ref{variation}.
Passing to slopes up to sign can only decrease the count.
\end{proof}

Together with Corollary~\ref{global} this proves Theorem~\ref{main}
for orientable manifolds.

\section{Orbifolds and nonorientable manifolds}\label{extensions}

\subsection{The data at a flexible cusp}
Let $M$ now be an orientable hyperbolic $3$-orbifold.
A cusp section is a Euclidean torus, a pillow $S^2(2,2,2,2)$ or a
Euclidean turnover (a sphere with three cone points). In the last
case the point group contains a rotation preserving no real line
in the translation plane. There is no invariant meridian direction.
These rigid cusps stay complete. Label the other, flexible cusps
and fix an oriented basis of the translation lattice on each.
For a torus this is the usual lattice. For a pillow the translation
torus is a two-sheeted cover, with a half-turn acting by $-1$ on
homology.

For a nonzero integral pair $a=(p,q)$ write $g=\gcd(|p|,|q|)$.
The primitive meridian is $\pm a/g$ and the stabilizer at a generic
point of the core has order $g$. A transverse disk has total angle
$2\pi/g$. These data specify the filling up to orbifold
homeomorphism, including at a pillow \cite[\S\S2.5 and 8.3.1]{BMP}.
For the latter this can also be seen by lifting to the translation
torus. The half-turn preserves the unoriented meridian and extends
over the solid torus with its specified core order, reversing the
core direction. We count the two signs separately.

Appendix~\ref{variation} gives the same local equations and volume
differential with the weights of Section~\ref{geo}. The arguments of
Sections~\ref{arcs}--\ref{scales} only require positive weights and
already allow all nonzero integral rows. Thus the long-filling
bound holds for these parents as well. With no flexible cusp only the
empty filling occurs.

\subsection{Lengths in a convergent sequence}
We give the geometric detail needed to apply the cutoff at
\emph{each} filled cusp. For orientable orbifolds we use
Dunbar--Meyerhoff \cite{DM} and \cite[\S8.1, Facts~1--4 and
Corollary~8.2]{BMP}. A bounded-volume sequence has a geometrically
convergent subsequence, volumes converge, and each volume occurs
only finitely often up to isometry. A pairwise distinct convergent
sequence $O_i\to M$ is eventually obtained by filling $M$.

Use the orbifold thick--thin decomposition of \cite[\S6.2.2]{BMP}.
A point is $\eps$-thin if some lift is displaced by at most $\eps$
by an element of order $>1/\eps$, including infinite order.
This convention accounts for high-order elliptics.
Choose $\eps$ sufficiently small that the thick part of $M$ is a
compact truncation with only cusps outside it
\cite[Corollary~6.3]{BMP}. By geometric convergence its thick part
and those of $O_i$ have orbifold bi-Lipschitz markings with constants
tending to one. Use these markings also on the boundaries.
After passage to a subsequence each boundary component corresponds
throughout to either a cusp or a tube. Write $K_i$ for the thick
part, $A_{ij}$ for the area of its $j$th boundary component and
$R_{ij}$ for the radius when the component bounds a tube.
The thick volumes and the boundary areas converge to those of the
truncated parent, and each limiting area is positive.

A cusp beyond a section of area $A$ has volume $A/2$ by integration
of $Ae^{-2s}$. In cylindrical coordinates about a geodesic the
metric is $dr^2+\sinh^2r\,d\theta^2+\cosh^2r\,dz^2$. A tube section
has area $c\sinh r\cosh r$ for a constant $c$ determined by the
group on the tube. Axial translations with a twist preserve the
area density, and a finite quotient divides all section areas
and the tube volume by the same degree. Thus the ratio of volume
to boundary area is
\[
 \frac{\int_0^R c\sinh r\cosh r\,dr}{c\sinh R\cosh R}
                         =\tfrac12\tanh R .
\]
It follows that
\begin{equation}\label{tube}
 \sum_{j\text{ bounding tubes}}\frac{A_{ij}}2(1-\tanh R_{ij})
       =\Vol K_i+\tfrac12\sum_j A_{ij}-\Vol O_i\longrightarrow 0 .
\end{equation}
Indeed, the limiting right side is zero by the cusp formula on $M$.
All terms on the left are nonnegative, so each filled radius tends
to infinity.

On the translation torus of the tube boundary a primitive meridian
has angular displacement $2\pi/g$ and zero axial displacement.
Its $g$-fold multiple, the coefficient being counted, has flat
geodesic length $2\pi\sinh R_{ij}$. For a pillow the boundary marking
lifts to the translation double cover since its translation subgroup
is characteristic. In fact every element outside that subgroup is
a half-turn. Lengths of paths in the boundary are compared by
the bi-Lipschitz constants, also on the lifted tori. Taking infima
in the corresponding classes gives the same comparison for flat
geodesic lengths. Each coefficient length in the fixed parent
lattice therefore diverges. Equivalence of norms gives divergence
of each finite height.

We can now repeat the omitted-sequence argument of
Proposition~\ref{cover} and the sum in Corollary~\ref{global},
using orbifold rigidity. This proves the orientable orbifold
assertion of Theorem~\ref{main}.

\subsection{Nonorientable manifolds}
If $X$ is nonorientable of volume $v\le V$, its orientable double
cover $P$ has volume $2v$. The isometry group of a finite-volume
hyperbolic manifold is finite. Its orientation-preserving subgroup
gives a quotient of volume at least the universal positive lower
bound $\nu$ for orientable hyperbolic $3$-orbifolds
\cite[Theorem~8.3]{BMP}. Hence
\[
 |\operatorname{Isom}^+(P)|\le 2V/\nu,\qquad
 |\operatorname{Isom}(P)|\le 4V/\nu .
\]
Every such $X$ covered by a given $P$ is a quotient by a free
orientation-reversing isometric involution. If $C_{\rm or}$ denotes
the bound already proved for orientable manifolds, the combined
count at $v$ is at most
$C_{\rm or}(V)+(4V/\nu)C_{\rm or}(2V)$. This completes the proof
of Theorem~\ref{main}.

\appendix
\section{The volume function and its values at filling points}\label{variation}

We verify the geometric inputs of Section~\ref{geo}, paying particular
attention to the metric whose volume is measured. For a manifold
the cover used below may be taken to be the identity.

\subsection{Peripheral logarithms}
Use the analytic family of representations $\rho_u$ near the
complete holonomy in \cite[Theorem~8.6, Proposition~8.7,
Lemma~8.8 and Corollary~8.9]{BMP}. On each flexible cusp choose
the basis in the order giving the boundary orientation of the
compact truncation. Suppressing the cusp index, the two translation
generators have simultaneous upper triangular representatives
\[
 \pm\begin{pmatrix}e^{u/2}&1\\0&e^{-u/2}\end{pmatrix},\qquad
 \pm\begin{pmatrix}e^{v/2}&\sigma\\0&e^{-v/2}\end{pmatrix}.
\]
Here $\sigma$ and $v$ may depend on all deformation coordinates.
At the complete structure the periods are $1,\sigma(0)$.
In the upper half-space oriented by $dx\wedge dy\wedge dt$, the
outward normal of the truncated region $t\le T$ points in the
positive $t$ direction. Thus $\Im\sigma(0)>0$.
Commutation gives
\[
 \sinh(v/2)=\sigma\sinh(u/2),\qquad
 v=u\,\sigma\,\frac{\phi(u)}{\phi(v)},\qquad
 \phi(w)=\frac{\sinh(w/2)}{w/2},\quad \phi(0)=1 .
\]
This proves the holomorphic extension of $\tau$ in \eqref{graph}.
In particular $u=0$ implies $v=0$. By
\cite[Propositions~8.10--8.11]{BMP} the structures with coefficients
in $\Z^2\setminus\{0\}$ or $\infty$ complete to the stated fillings.
The primitive meridian has logarithm $2\pi\ii/g$ by \eqref{fill}.
At an unfilled cusp the end stays complete.

\subsection{A volume on the unfilled parent}
Choose a fixed orientation-preserving manifold cover $\widehat M\to M$
of finite degree $d$, possible by Selberg's lemma applied to the
finitely generated linear orbifold group \cite[\S6.2.3]{BMP}.
Define
\[
 \cV(u)=d^{-1}\,\operatorname{vol}
                \bigl(\widehat M,\rho_u|_{\pi_1\widehat M}\bigr)
\]
using the representation volume of Pitsch and Porti \cite{PP}, with
the normalization of their Lemma~4 for $n=2$ (matrix size here).
Their formula applies to projective representations as explained
in their introduction.

We check its differentiability hypotheses along any real analytic
path. The family above permits analytic triangularization at each
flexible cusp. On a cover cusp take the corresponding products of
the two triangular matrices in the translation sublattice.
With the signs chosen near the unipotent matrices, the upper triangular
logarithms vary analytically by the local matrix logarithm near
spectrum $\{1\}$. At a rigid cusp the peripheral representation stays
conjugate to the complete one \cite[proof of Lemma~8.13]{BMP}.
For a nontrivial translation with unipotent representative $T$ the
kernel of $T-I$ varies analytically since its rank is constant.
It is the common fixed line. Completing a local nonzero section to
a basis gives the required triangularization, with zero diagonal
logarithms. In either case a local conjugating basis can be rescaled
analytically to determinant one.

Take the two positively ordered generators on a cover torus in
the order called $l_i,m_i$ in \cite{PP}. Write their upper triangular
matrix logarithms as $a,b$, and their complex multiplier logarithms
as $\widehat u,\widehat v$. The diagonal entries are respectively
$\pm\widehat u/2$ and $\pm\widehat v/2$. Only diagonal entries
contribute to the trace of a product of triangular matrices.
Theorem~1 of \cite{PP} gives the contribution
\begin{align*}
 \tr(\Re b\,\Im da-\Re a\,\Im db)
 &=\tfrac12(\Re\widehat v\,d\Im\widehat u
             -\Re\widehat u\,d\Im\widehat v)\\
 &=-\tfrac12\det(\widehat X,d\widehat Y).
\end{align*}
If $P$ has the cover basis as rows relative to the parent translation
basis, then $\widehat X=PX$ and $\widehat Y=PY$ in column notation.
The determinant scales by $k=\det P>0$, the index of translation
lattices. The covering degree at this end is $k$ for a torus and $2k$
for a pillow. Over each fixed parent cusp the end degrees sum to $d$.
After division by $d$ the weights are therefore $1$ and $1/2$.
Rigid ends contribute zero. This proves the differential in
\eqref{vol}. Its coefficients are real analytic, so integration on
radial segments in a small ball gives a real analytic function.

\subsection{Identification with the actual volume}
A formula for a differential alone does not establish the values at
filled points. In the relative integral description
\cite[Lemma~4, Proposition~11 and Definition~6, (8)]{PP}, the volume
of the restricted representation on a truncated core is the integral
of the pulled-back hyperbolic volume form minus the integrals of
boundary primitives. For each end the primitive $\beta$ satisfies
$d\beta=\Omega_{\mathbb H^3}$ and has bounded pointwise norm.
Indeed for matrix size two the upper triangular group acts transitively
by isometries on $\mathbb H^3$, and the form is invariant under it.
Conjugation gives the corresponding form for the chosen peripheral
fixed point. On a collar the two boundary contributions at different
cutoffs differ by the intervening volume integral, by Stokes' theorem.
Thus the relative integral is unchanged on moving the truncations.

At an integral filling use the developing map from
\cite[Proposition~8.11]{BMP} on the complement of the filling cores
and pull it back to the fixed manifold cover there. At each complete
end move the section out the cusp. At each filled end take equidistant
sections with radius tending to zero about the new core. Their areas
tend to zero, in the latter case as a constant times $\sinh r\cosh r$.
The covering degrees are fixed, so the same holds upstairs. The
bounded boundary forms have integrals tending to zero. The interior
integral tends to $d$ times the hyperbolic volume of the completion,
since removing the cores does not change three-dimensional volume.
Division by $d$ gives the desired value of $\cV$, including at the
empty filling.

The cover was used only away from the cores. In general if
$\widehat z=Pz$, the corresponding coefficient column upstairs is
$(P^{-1})^{\mathsf T}a$, which need not be integral even for integral
$a$. No extension of this cover over every filling is required.

\section{An auxiliary curve for one varying cusp}\label{one}

For one varying cusp the interpolation step has a direct proof
using Fourier modes on a circle. It gives an explicit auxiliary
degree without analytic division.

\begin{proposition}
Uniformly in all the fixed parameters of Section~\ref{cond}, for any
one volume $v$ the sufficiently long integral pairs $(p,q)$ attaining
$v$ lie on a single nonzero real polynomial curve of degree at most
$12$. The polynomial may depend on the level and on the fixed data.
\end{proposition}
\begin{proof}
Use $m=1$ in Lemma~\ref{uniform} and put
$s^2=V_\lambda(0)-v$. For a nonempty long level, $s>0$ is uniformly
small. After a real analytic change of the two local coordinates,
the level is a circle $y_1^2+y_2^2=s^2$. To see uniformity, write
$V_\lambda(0)-V_\lambda(x)=x^t P_\lambda(x)x$ by the integral
Taylor formula. The matrix $P_\lambda(x)$ is symmetric positive
definite with eigenvalues uniformly bounded above and away from zero.
Explicitly,
\[
 P_\lambda(x)=-\int_0^1(1-t)D^2 V_\lambda(tx)\,dt .
\]
This matrix is analytic by termwise integration of a convergent
power series. Its positive square root $S=P_\lambda(x)^{1/2}$
is analytic. For instance, on symmetric matrices the derivative
of $S\mapsto S^2$ is $T\mapsto ST+TS$. In an orthonormal eigenbasis
it multiplies entry $ij$ by the sum of two positive eigenvalues,
hence is invertible. Apply the implicit function theorem and
uniqueness of the positive square root. Now $y=Sx$ satisfies
$\norm{y}^2=x^tP_\lambda(x)x$ and the derivative at zero is
$P_\lambda(0)^{1/2}$. It is invertible. The parameter-dependent
inverse function theorem and finitely many compact parameter charts
give a common small ball of $y$ on which each inverse is defined.
The bounds on $P_\lambda$ imply $\norm{x}\asymp\norm{y}$ there.
In the new coordinates the coefficient map still has the form
$(G_1,G_2)/B$ with analytic numerators and denominator, and
$B\ge c s^2$ on the circle.

There are $\mu=\binom{14}{2}=91$ monomials of degree at most $12$
in $p,q$. Choose any $\mu$ distinct integral pairs on the level,
if available. Multiply each row of the evaluation matrix by the
corresponding $B^{12}$. Its columns are now evaluations of
\[
      B^{12-i-j}G_1^iG_2^j,\qquad i+j\le 12 .
\]
By \eqref{den}, $G_i=O(\norm y)$ and $B=O(\norm{y}^2)$. Thus each column vanishes
to order at least $24-i-j\ge12$ at $y=0$.
If the original integer determinant were nonzero, the scaled
determinant would have absolute value at least
\[
                     c^{12\mu}s^{24\mu}=c^{1092}s^{2184}.
\]
Label the row angles $\theta_a$ for $1\le a\le\mu$.
For an arbitrary angle write $y=s(\cos\theta,\sin\theta)$.
A monomial $y_1^b y_2^{j-b}$ becomes $s^j$ times a product of $j$
factors $\cos\theta$ or $\sin\theta$. Each factor is a linear
combination of $e^{\ii\theta}$ and $e^{-\ii\theta}$. After multiplying,
the angular factor has frequencies between $-j$ and $j$.
Thus in the Taylor series for each
column the coefficient of $s^j$ is a trigonometric polynomial supported
on the frequencies $-j,\ldots,j$. A term with frequency $n$ can
occur only at order at least $\max(12,|n|)$. Expand the determinant
first by columns, then by frequencies. Repeated frequencies give
proportional columns, since the vector associated to frequency $n$
is always $(e^{\ii n\theta_a})_{1\le a\le\mu}$ times a scalar.
Hence every surviving term uses $\mu$ distinct integers. Its total order is at least
\[
             \sum_{n=-45}^{45}\max(12,|n|)
              =2(1+\cdots+45)+12^2=2214.
\]
These frequencies minimize the sum since the cost is nondecreasing
in the absolute value. For clarity,
$\sum_{n=-45}^{45}|n|=45\cdot46=2070$.
Raising all costs below $12$ up to $12$ adds
$12+2\sum_{j=1}^{11}(12-j)=144$.
We have ignored any extra restrictions from parity, which could
only increase the lower bound on the order.
Taylor truncation at order $2213$, with
uniform remainder on the compact parameter charts and the circle
of directions, gives a determinant bound $O(s^{2214})$. This estimate
is uniform even when the angles depend on $s$. In fact a term using
a remainder already has the required order since every other column
is bounded. Among the finitely many terms with no remainder the
frequency argument eliminates every lower order. If the original
determinant were nonzero, division by $s^{2184}$ would give
$c^{1092}\le C s^{30}$, impossible for all sufficiently small $s$.
Thus every $91$-row minor of the evaluation matrix vanishes.
Its rows span a proper subspace of $\R^{91}$, also when fewer
than $91$ pairs occur. A nonzero vector orthogonal to all the rows
gives the coefficients of the asserted polynomial.

\end{proof}
The degree controls the auxiliary equation. The bound on the number
of integral pairs follows from Section~\ref{scales}.

\section*{Methodology and review status}
The author used OpenAI's ChatGPT and Codex to develop and examine
the proposed arguments, search the literature and generate most of
the manuscript. The author's reading has focused on the opening
sections. The author has yet to check the proofs of
Propositions~\ref{noarc} and~\ref{exact} in detail and welcomes
independent scrutiny of these steps. The author takes responsibility
for the submission.

\end{document}